\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\inc}{\operatorname{inc}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\bp}{\operatorname{bp}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\lc}{\lceil}
\newcommand{\rc}{\rceil}
\newcommand{\Dseg}{D_{\mathrm{seg}}}

\title{Parametric closure on semiorders:\\ a superlinear lower bound and a width-sensitive upper bound}
\author{Zackary Loevseth\\[2pt]
\small Independent researcher}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In the parametric closure problem the elements of a finite partial order
carry weights that are affine functions of a parameter $\lambda$, and one
asks for a maximum-weight down-set for every $\lambda$.  Eppstein proved
that for semiorders the optimal value, as a function of $\lambda$, has
$O(n\log n)$ breakpoints (indeed the polygon of projected down-sets has
$O(n\log n)$ vertices), and wrote that he had been unable to find any
family of partial orders with a nonlinear lower bound.  We show that
semiorders of height two with $n$ elements can have $\Omega(n\,\alpha(n))$
breakpoints, where $\alpha$ is the inverse Ackermann function, by encoding
upper envelopes of line segments into semiorders.  In the other direction
we give a short self-contained proof that for a semiorder of width $r$ the
optimal value has at most $2n(3+\lc\log_2r\rc)-1$ breakpoints and the
polygon has at most $4n(2+\lc\log_2r\rc)$ vertices; both counts are also
$O(n\log(2+\inc(P)/n))$, where $\inc(P)$ is the number of incomparable
pairs.  Finally we observe that, through the selection reduction,
Mulmuley's lower bound for parametric minimum cuts gives incidence posets
of graphs with $2^{\Omega(\sqrt n)}$ breakpoints, improving the $\Omega(n)$
lower bound listed for two-dimensional shadows of order polytopes.  The two
bounds for semiorders have formal proofs in Lean, in which the segment
families of Wiernik and Sharir behind the lower bound are a hypothesis.
\end{abstract}

\section{Introduction}

Let $P$ be a finite partial order on $n$ elements, and give each element
$x$ a weight $w_x(\lambda)=\lambda v_{x,1}+v_{x,2}$ that is an affine
function of a real parameter, with $v_x=(v_{x,1},v_{x,2})\in\R^2$.  A
\emph{down-set} is a set $I$ with $y\in I$ whenever $y<x\in I$.  The
\emph{parametric closure problem} asks, for every $\lambda$, for a down-set
$I$ maximizing $\sum_{x\in I}w_x(\lambda)$ \cite{Eppstein2018}.  Write
$J(P)$ for the family of down-sets, $\sigma(I)=\sum_{x\in I}v_x$, and
\[
 Q(P,v)=\conv\{\sigma(I):I\in J(P)\}\subset\R^2 .
\]
The optimal value is $\varphi(\lambda)=\max_{p\in Q(P,v)}(\lambda
p_1+p_2)$, a convex piecewise-affine function.  We write $h(P,v)$ for the
number of its affine pieces, which is one more than its number of
breakpoints and equals the number of points of $Q(P,v)$ that are the
\emph{unique} optimum for some $\lambda$ (Lemma~\ref{lem:count}); and
$f(P,v)$ for the number of vertices of $Q(P,v)$.  (At a breakpoint many
down-sets, and many points, can be optimal; they are not counted
separately.)  Thus $h\le f$, and $f$ is the complexity of the polygon
studied by Eppstein \cite{Eppstein2018}.  The order polytope
$\mathcal O(P)$ has the indicator vectors of the up-sets as its vertices
\cite{Stanley1986}, and the complements of the up-sets are the down-sets.
So if $V\colon\R^P\to\R^2$ is the linear map with columns $v_x$, then
$Q(P,v)=\sum_xv_x-V(\mathcal O(P))$, and $f(P,v)$ is the number of vertices
of the image of the order polytope under $V$.  This image can be a point or
a segment; when it is two-dimensional, as it is whenever $h(P,v)>2$, it is
a two-dimensional \emph{shadow} in the language of \cite{BlackCriado2026}.

A \emph{semiorder} is given by utilities $u_x\in\R$ and a threshold
$\theta>0$, with $x<y$ if and only if $u_x\le u_y-\theta$
\cite{Eppstein2018}.  Eppstein proved that $f(P,v)=O(n\log n)$ for every
$n$-element semiorder \cite[Theorem~1]{Eppstein2018}, and obtained
polynomial bounds for several other classes.  He also wrote that he had
been unable to obtain a family of partial orders with a nonlinear lower
bound on the complexity of the polygon, or a nontrivial upper bound for
unrestricted partial orders \cite[Section~1.4]{Eppstein2018}.  The 2026
table of known shadow bounds \cite[Table~1]{BlackCriado2026} lists
$\Omega(n)$ and $O(2^n)$ for order polytopes, citing \cite{Eppstein2018}.

Let $h_{\max}(n)$ be the largest value of $h(P,v)$ over semiorders $P$ with
$n$ elements and all $v$, and let $\Dseg(N)$ be the largest number of
pieces of the upper envelope of $N$ line segments (defined in
Section~\ref{sec:lower}).  Our main result is the following.

\begin{theorem}\label{thm:intro-lower}
For $n\ge6$, $h_{\max}(n)\ge\Dseg(\lfloor n/6\rfloor+1)$, witnessed by
semiorders of height at most two with integer weights.  Consequently
$h_{\max}(n)\ge(\alpha(n)-3)\,n/12$ for all sufficiently large $n$, where
$\alpha$ is the inverse Ackermann function of Section~\ref{sec:lower}, so
$h_{\max}(n)=\Omega(n\,\alpha(n))$.
\end{theorem}

The second statement follows from the first and the construction of
Wiernik and Sharir \cite{WiernikSharir1988}, which shows that the upper
bound $O(N\alpha(N))$ of Hart and Sharir on $\Dseg(N)$ is tight in the
worst case; Proposition~\ref{prop:allN} gives the form we need, for every
large $N$.  For the first,
we show (Section~\ref{sec:lower}) that every word in two letters is the
cut word of a semiorder of height at most two, and that for $N$ prescribed
segments one can choose a word of length $6(N-1)$ and weights so that the
optimal value function follows the envelope closely enough that each piece
of the envelope yields its own piece of $\varphi$.

In the other direction we give an explicit width-sensitive form of
Eppstein's bound.  The \emph{width} $r$ of $P$ is the largest size of an
antichain, and $\inc(P)$ is the number of unordered pairs of distinct
incomparable elements.

\begin{theorem}\label{thm:intro-upper}
For every semiorder $P$ with $n\ge1$ elements and width $r$, and every
$v\in(\R^2)^n$,
\[
 h(P,v)\le 2n\bigl(3+\lc\log_2r\rc\bigr),\qquad
 f(P,v)\le 4n\bigl(2+\lc\log_2r\rc\bigr),
\]
and $h(P,v)$ and $f(P,v)$ are $O\bigl(n\log(2+\inc(P)/n)\bigr)$.  Moreover
$f(P,v)\le 4n(1+\lc\log_2n\rc)$.
\end{theorem}

The proof (Section~\ref{sec:upper}) cuts the utility line into intervals of
length $\theta$, which reduces the problem to semiorders of height at most
two, and treats those by a divide and conquer on their cut words.  It is
different from Eppstein's quadtree argument and gives explicit constants.
For bounded width the worst case is therefore linear.  Before padding, the
semiorders behind Theorem~\ref{thm:intro-lower} have width $n/2$, and for
semiorders in general the two theorems give
$\Omega(n\alpha(n))\le h_{\max}(n)\le O(n\log n)$.
An earlier note of mine \cite{HayosoAi2026} proved $h(P,v)\le 1+n+\inc(P)$,
and hence $h(P,v)\le 1+rn-\binom r2$ for semiorders of width $r$;
Theorem~\ref{thm:intro-upper} improves the dependence on $r$ from linear to
logarithmic.

For partial orders that are not semiorders, height two already allows
growth exponential in $\sqrt n$.  This is not new in substance.  The
\emph{incidence poset} of a graph has the vertices as minimal elements and
the edges as maximal elements, each edge above its two ends.  Through the
selection model \cite{Rhys1970,Balinski1970}, an $s$--$t$ minimum cut
problem with capacities that are nonnegative affine functions of $\lambda$
on an interval is a closure problem on an incidence poset
(Proposition~\ref{prop:transfer}), and Mulmuley's graphs
\cite{Mulmuley1999}, built to show that parametric minimum cuts can have
exponentially many breakpoints, then give the following.

\begin{corollary}\label{cor:intro-exp}
For every $k\ge1$ there are incidence posets of graphs with $2(k+1)^2$
elements and integer weights with $h(P,v)\ge2^k$.  Hence order polytopes
on $n$ elements can have two-dimensional shadows with $2^{\Omega(\sqrt n)}$
vertices.
\end{corollary}

We state it because we did not find this transfer of parametric minimum-cut
lower bounds to parametric closure or to shadows of order polytopes in the
literature, and \cite[Table~1]{BlackCriado2026} still lists $\Omega(n)$.
Section~\ref{sec:exp} also gives a short direct construction
(Proposition~\ref{prop:direct}) with at least $2^k$ pieces on $k(k+1)$
elements,
which uses the same idea as Mulmuley's graphs: pairs of choices forced on
nested parameter intervals.  For $k\ge2$ these posets contain an induced
$2+2$, so they are not semiorders, and for semiorders
Theorem~\ref{thm:intro-upper} rules out anything beyond $O(n\log n)$.

\paragraph{Related work.}  Parametric minimum cuts have long been used to
solve closure and selection problems for all parameter values at once; the
known lower bounds on numbers of breakpoints for many parametric problems
are surveyed in \cite{NRTW2025}.  Davenport--Schinzel sequences also appear
in the study of vertices of partition polytopes \cite{AviranOnn2002}.
Eppstein's bounds for series-parallel orders rest on formulas that combine
Minkowski sums and convex hulls of unions in the plane; a recent preprint
\cite{Gebendorfer2026} bounds the number of faces of such formulas in
higher dimensions.

\section{Preliminaries}\label{sec:prelim}

Throughout, a polygon is the convex hull of a nonempty finite subset of
$\R^2$ (it may be a point or a segment).  For a polygon $K$ let
$L_\lambda(p)=\lambda p_1+p_2$, let
$\varphi_K(\lambda)=\max_{p\in K}L_\lambda(p)$, a convex piecewise-linear
function, and let $\bp(\varphi_K)$ be its set of breakpoints.  Let $h(K)$ be
the number of points of $K$ that are the unique maximizer of $L_\lambda$
over $K$ for some $\lambda\in\R$, and $f(K)$ the number of vertices of $K$
(a point has one, a nondegenerate segment two).  For a partial order we put
$h(P,v)=h(Q(P,v))$ and $f(P,v)=f(Q(P,v))$; by Lemma~\ref{lem:count},
$h(P,v)$ is the number of affine pieces of the optimal value function, and a
point counted by $h(P,v)$ is a vertex of $Q(P,v)$, equal to $\sigma(I)$ for
a down-set $I$ that is optimal for some $\lambda$.  The \emph{height} of
$P$ is the largest size of a chain, and integer weights mean
$v\in(\Z^2)^n$.

\begin{lemma}\label{lem:count}
$h(K)=1+|\bp(\varphi_K)|$.  If $D(K)$ is the finite set of unit vectors $u$
for which $\arg\max_{p\in K}\langle u,p\rangle$ is not a single point, then
$f(K)=|D(K)|$ when $D(K)\ne\emptyset$, and $f(K)=1$ otherwise.
\end{lemma}

\begin{proof}
On an open interval containing no breakpoint, $\varphi_K$ is affine.  If
two distinct points $p\ne p'$ both maximized $L_\lambda$ for some
$\lambda$ in the interval, then either $p_1\ne p'_1$, and the one-sided
derivatives of $\varphi_K$ at $\lambda$ (the least and greatest first
coordinates of maximizers) differ, contradicting differentiability; or
$p_1=p'_1$ and $p_2\ne p'_2$, which is impossible for two maximizers.  So
the maximizer is unique throughout the interval and locally constant, hence
constant.  Across a breakpoint the derivative, which is the first
coordinate of the maximizer, strictly increases, so different intervals
have different maximizers.  If $p$ is the unique maximizer of
$L_{\lambda_0}$, it stays the unique maximizer on a neighbourhood of
$\lambda_0$ (the vertex set is finite), which meets one of the intervals.
Hence the unique maximizers are in bijection with the
$1+|\bp(\varphi_K)|$ intervals.

If $K$ is a point, $D(K)=\emptyset$ and $f(K)=1$.  If $K$ is a
nondegenerate segment, $D(K)$ consists of its two unit normals, and the
two complementary open half-circles expose its two endpoints.  If $K$ has
nonempty interior, $D(K)$ is the set of outward unit edge normals, and $K$
has as many edges as vertices.
\end{proof}

\begin{lemma}\label{lem:ops}
Let $K,K_1,\dots,K_N$ be polygons and $Z=c+\sum_{i=1}^g[0,z_i]$ a zonotope
with $g$ generators $z_i\in\R^2$.
\begin{enumerate}[label=(\alph*)]
\item $h(\conv\bigcup_iK_i)\le\sum_ih(K_i)$ and
 $f(\conv\bigcup_iK_i)\le\sum_if(K_i)$.
\item $h(K+Z)\le h(K)+g$ and $f(K+Z)\le f(K)+2g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A point that uniquely maximizes a linear functional over
$K=\conv\bigcup K_i$ is an extreme point of $K$, hence lies in some $K_i$,
and uniquely maximizes the same functional over that $K_i$.  Applied to the
functionals $L_\lambda$, and then to all linear functionals, this gives the
two inequalities.

(b) $\varphi_{K+Z}=\varphi_K+\varphi_Z$ and
$\varphi_Z(\lambda)=L_\lambda(c)+\sum_i\max\{0,\lambda z_{i,1}+z_{i,2}\}$,
whose breakpoints lie in $\{-z_{i,2}/z_{i,1}:z_{i,1}\ne0\}$.  A sum of two
functions differentiable at $\lambda$ is differentiable there, so
$\bp(\varphi_{K+Z})\subseteq\bp(\varphi_K)\cup\bp(\varphi_Z)$, and
Lemma~\ref{lem:count} gives the first bound.  For the second, the face of
$K+Z$ in direction $u$ is the sum of the faces of $K$ and $Z$, so
$D(K+Z)=D(K)\cup D(Z)$, and the face of $Z$ is a point unless
$u\perp z_i$ for some nonzero $z_i$, so $|D(Z)|\le2g$.
\end{proof}

\section{Semiorders of height at most two as words}\label{sec:words}

A \emph{word} is a finite sequence $w=c_1\cdots c_m$ of letters, each an
\emph{$a$-letter} or a \emph{$b$-letter}, each carrying a vector
$v_c\in\R^2$.  For a cut $t\in\{0,\dots,m\}$ put
\[
 Z_t(w)=\sum_{\substack{i\le t\\ c_i\ a\text{-letter}}}v_{c_i}
 +\sum_{\substack{i\le t\\ c_i\ b\text{-letter}}}[0,v_{c_i}]
 +\sum_{\substack{i>t\\ c_i\ a\text{-letter}}}[0,v_{c_i}],\qquad
 G(w)=\conv\bigcup_{t=0}^{m}Z_t(w).
\]

Let $P$ be a semiorder with utilities in $[\omega,\omega+2\theta)$ for some
$\omega$, and call $A=\{x:u_x<\omega+\theta\}$ and $B=\{x:u_x\ge\omega+\theta\}$
its lower and upper bands.  Each band is an antichain (two of its
utilities differ by less than $\theta$), no element of $A$ lies above an
element of $B$, and $P$ has height at most two.  List
$A=\{a_0,\dots,a_{p-1}\}$ and $B$ by increasing utility (ties by a fixed
labelling).  For $b\in B$ the elements of $A$ below $b$ form the prefix
$\{a_0,\dots,a_{\phi(b)-1}\}$, where $\phi(b)=|\{a\in A:u_a\le
u_b-\theta\}|$, and $\phi$ is nondecreasing along $B$.  The \emph{cut word}
of $P$ lists $a_0,\dots,a_{p-1}$ as $a$-letters and inserts each $b\in B$, as
a $b$-letter, directly after $a_{\phi(b)-1}$ (at the front if $\phi(b)=0$),
elements of $B$ with equal $\phi$ in their order.

\begin{lemma}[Cut representation]\label{lem:cut}
Let $w$ be the cut word of $P$, with the vectors of $v$.  Then
$J(P)=\bigcup_t\cF_t$, where $\cF_t$ consists of the sets made of all
$a$-letters before the cut $t$, any subset of the $b$-letters before the
cut, and any subset of the $a$-letters after it.  Consequently
$Q(P,v)=G(w)$.
\end{lemma}

\begin{proof}
A set in $\cF_t$ is a down-set: each of its $b$-letters stands before the
cut, and all $a$-letters below it stand before it, hence before the cut,
and are included; there are no other comparabilities.  Conversely let
$I=D\cup U$ be a down-set with $D\subseteq A$, $U\subseteq B$.  If
$U=\emptyset$ then $I\in\cF_0$.  Otherwise let $y$ be the last letter of
$U$ in $w$ and cut directly after it.  The $b$-letters before the cut
include $U$; the $a$-letters before the cut are $a_0,\dots,a_{\phi(y)-1}$,
which lie in $D$ because $y\in I$; the rest of $D$ stands after the cut.
So $I\in\cF_t$.  Finally $\{\sigma(I):I\in\cF_t\}$ is a translate of a
Minkowski sum of two-point sets, whose convex hull is $Z_t(w)$.
\end{proof}

\begin{lemma}[Every word is a cut word]\label{lem:realize}
Let $w=c_1\cdots c_m$ be a word.  Put $\theta=m+1$, and give the letter at
position $i$ the utility $i$ if it is an $a$-letter and $\theta+i$ if it is
a $b$-letter.  The resulting semiorder $P_w$ has height at most two, its
only comparabilities are $c_i<c_j$ for an $a$-letter $c_i$ and a $b$-letter
$c_j$ with $i<j$, and its cut word (with $\omega=0$) is $w$.  Hence
$Q(P_w,v)=G(w)$.
\end{lemma}

\begin{proof}
Two letters of the same kind have utilities differing by at most
$m-1<\theta$.  For an $a$-letter at $i$ and a $b$-letter at $j$,
$i\le\theta+j-\theta$ holds iff $i\le j$, that is $i<j$, and the reverse
comparison never holds.  The $a$-letters have utilities in $[0,\theta)$ and
the $b$-letters in $[\theta,2\theta)$, and the $b$-letter at $j$ has
$\phi$ equal to the number of $a$-letters before position $j$, so the
construction of the cut word puts it back at position $j$.
\end{proof}

For a word with affine weights $\ell_c(\lambda)=L_\lambda(v_c)$, the
support function of $Z_t(w)$ at $\lambda$ is
$\sum_{a}\ell_a^+ +\sum_{i\le t}\psi_{c_i}$, where the first sum runs
over all $a$-letters, $z^{\pm}=\max\{\pm z,0\}$, and $\psi_c=\ell_c^+$ for a
$b$-letter and $\psi_c=-\ell_c^-$ for an $a$-letter.  Hence
\begin{equation}\label{eq:support}
 \varphi_{G(w)}(\lambda)=\sum_a\ell_a^+(\lambda)+\max_{0\le t\le m}S_t(\lambda),
 \qquad S_t=\sum_{i\le t}\psi_{c_i}.
\end{equation}

\section{The lower bound}\label{sec:lower}

Let $\mathcal L$ be a family of $N\ge2$ segments, the $i$th the graph of an
affine function $g_i$ on an interval $[l_i,r_i]$ with $l_i<r_i$, and assume
that no two of them agree on an interval of positive length.  Their
\emph{upper envelope} is $E(x)=\max\{g_i(x):x\in[l_i,r_i]\}$, defined on
$\bigcup_i[l_i,r_i]$.  Reading from left to right the index of the segment
that attains $E$ (ignoring the finitely many points where two segments meet
or a segment ends), and merging repeated consecutive indices, gives a
sequence of length $D(\mathcal L)$ with no two consecutive entries equal; we
call its entries the \emph{pieces} of the envelope.  Let $\Dseg(N)$ be the
largest value of $D(\mathcal L)$ over such families of $N$ segments.

\begin{theorem}\label{thm:lower}
For every such family there is a word of length $6(N-1)$, and so by
Lemma~\ref{lem:realize} a semiorder $P$ of height at most two with
$6(N-1)$ elements, and vectors $v$ with $h(P,v)\ge D(\mathcal L)$.  If the
segments have rational endpoints, $v$ can be taken integral.
\end{theorem}

\begin{proof}
Choose sample points $x_1<x_2<\cdots<x_{D}$, one in the interior of each
piece, away from all endpoints and crossing points, and let $i_j$ be the
index of the $j$th piece: $g_{i_j}(x_j)>g_i(x_j)$ for every other $i$ with
$x_j\in[l_i,r_i]$, and $i_j\ne i_{j+1}$.  For segments not defined at $x_j$
let $\delta_{ij}>0$ be the distance from $x_j$ to $[l_i,r_i]$, choose $M>0$
larger than every quotient $(g_i(x_j)-g_{i_j}(x_j))/\delta_{ij}$, and put
\[
 F_i(x)=g_i(x)-[M(l_i-x)]^+-[M(x-r_i)]^+ ,
\]
the extension of $g_i$ to $\R$ with a steep penalty outside $[l_i,r_i]$.
Then $F_{i_j}(x_j)>F_i(x_j)$ for every $i\ne i_j$.

Build $w$ from $N-1$ blocks.  Block $i$ ($1\le i\le N-1$) consists of six
letters, listed with their weights (affine functions of $x$) and their
increments $\psi$:
\[
\begin{array}{lll}
 a:& M(x-l_{i+1}) & -[M(l_{i+1}-x)]^+\\
 a:& M(r_{i+1}-x) & -[M(x-r_{i+1})]^+\\
 a:& \Delta_i & \min\{0,\Delta_i\}\\
 b:& M(l_i-x) & [M(l_i-x)]^+\\
 b:& M(x-r_i) & [M(x-r_i)]^+\\
 b:& \Delta_i & \max\{0,\Delta_i\}
\end{array}
\qquad\text{where }\Delta_i=g_{i+1}-g_i .
\]
The six increments sum to $F_{i+1}-F_i$.  The first three are $\le0$ and
the last three $\ge0$ at every $x$, so within a block no prefix sum exceeds
the larger of the two values at the ends of the block.  With block ends
$t_i=6(i-1)$ ($1\le i\le N$) we get $S_{t_i}=F_i-F_1$ and
$\max_tS_t=\max_iF_i-F_1$, so by \eqref{eq:support}
\[
 \varphi_{G(w)}=\sum_a\ell_a^+-F_1+\max_iF_i .
\]

Moving each $x_j$ slightly keeps their order and all the strict
inequalities above, so we may assume that no $x_j$ is a breakpoint of
$\varphi_{G(w)}$.  Then the functional $L_{x_j}$ has a unique maximizer
$p_j$ over $G(w)$.  The zonotope $Z_{t_{i_j}}(w)\subseteq G(w)$ attains
the maximum, so $p_j\in Z_{t_{i_j}}(w)$.  If $p_{j+1}=p_j$, then
$Z_{t_{i_j}}(w)$ would attain the maximum at $x_{j+1}$, that is
$F_{i_j}(x_{j+1})\ge F_{i_{j+1}}(x_{j+1})$, which is false.  The set of
$\lambda$ at which a given point of $G(w)$ is the unique maximizer is an
interval (it is cut out by finitely many strict affine inequalities), so a
point cannot be the unique maximizer at $x_j$ and at $x_{j'}$ without being
so at $x_{j+1}$, for $j<j'$.  Hence the $p_j$ are pairwise distinct, and
$h(G(w))\ge D(\mathcal L)$.

For integrality, choose the $x_j$ and $M$ rational.  Rational endpoints give
rational coefficients for the $g_i$, so all weights are affine with rational
coefficients, and multiplying every vector by a common denominator scales
$G(w)$ without changing $h$.
\end{proof}

\paragraph{Segment families of every size.}  We use the Ackermann functions
of \cite[Section~2.1]{WiernikSharir1988}: $A_1(m)=2m$, $A_i(1)=2$ and
$A_i(m)=A_{i-1}(A_i(m-1))$ for $i,m\ge2$, and we let
$\alpha(x)=\min\{i\ge1:A_i(i)\ge x\}$.  By induction $A_i(m)\ge2m$, hence
$A_i(m)\ge2A_i(m-1)$ for $i,m\ge2$; in particular each $A_i$ and the
diagonal $i\mapsto A_i(i)$ are increasing.

\begin{proposition}\label{prop:allN}
If $\alpha(N)\ge10$, then $\Dseg(N)\ge(\alpha(N)-2)\,N/2$.
\end{proposition}

\begin{proof}
Wiernik and Sharir define integers $C_k(m)$ ($k,m\ge1$) with
$C_k(m)\le A_k(m+3)$ for $k\ge4$ \cite[Section~2.1(5)]{WiernikSharir1988}
and sequences $S(k,m)$ on $mC_k(m)$ symbols, of length greater than
$(km-2)C_k(m)+1$ \cite[Theorems~2.1(a) and~2.2]{WiernikSharir1988}.  They
construct a family $G(k,m)$ of $mC_k(m)$ closed nonvertical segments, no
endpoint of one lying on another, whose lower envelope, read from left to
right, follows the segments in the order $S(k,m)$
\cite[Section~3.1 and Theorem~3.2, P2 and P4B]{WiernikSharir1988}.
Reflecting in the horizontal axis turns the lower envelope into an upper
one.  No two of the segments agree on an interval of positive length, since
otherwise an endpoint of one would lie on the other.  For $m=2$ this gives a
family of $s=2C_k(2)$ segments with more than $(2k-2)C_k(2)+1>(k-1)s$
pieces.

Let $k=\alpha(N)-1\ge9$, so that $A_k(k)<N$.  Then
$s\le2A_k(5)\le2^{6-k}A_k(k)<N$.  Place $q=\lfloor N/s\rfloor\ge1$ copies
of this family, translated to pairwise disjoint $x$-ranges, and $N-qs$
further segments on ranges disjoint from these and from each other.  On
each range the envelope of the union is the envelope of the part placed
there, and different parts use different segments, so the numbers of pieces
add up.  Since $qs\ge N/2$, $\Dseg(N)\ge q(k-1)s\ge(k-1)N/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro-lower}]
Let $n\ge6$ and $N=\lfloor n/6\rfloor+1$, so $N\ge2$ and $6(N-1)\le n$.
For fixed $N$ the envelope changes segment only at endpoints and crossing
points, so $D(\mathcal L)$ is bounded and some family $\mathcal L$ of $N$
segments has $D(\mathcal L)=\Dseg(N)$.  Fix one sample point in each of its
pieces as in the proof of Theorem~\ref{thm:lower}.  Every sample point has
positive distance from every endpoint, so moving all endpoints by small
enough amounts keeps, at every sample point, the set of segments defined
there and the one that is strictly highest.  Among such moves choose one
with rational endpoints after which no two segments lie on a common line.
Then no two segments agree on an interval, and consecutive sample points
still lie in pieces of different segments, so the new family has at least
$\Dseg(N)$ pieces.  Theorem~\ref{thm:lower} gives a word of length
$6(N-1)$ with integer vectors and $h\ge\Dseg(N)$.
Prepend $n-6(N-1)$ $a$-letters with zero vector.  An $a$-letter with zero
vector contributes nothing to any $Z_t$, so $G(w)$ is unchanged, and by
Lemma~\ref{lem:realize} the longer word is the cut word of a semiorder of
height at most two with $n$ elements.  This proves the first statement.

For the second, let $n$ be so large that $j=\alpha(n)-1\ge10$.  Then
\[
 n>A_j(j)=A_{j-1}(A_j(j-1))\ge A_{j-1}(2j-2)\ge2^{j-1}A_{j-1}(j-1),
\]
so $A_{j-1}(j-1)<n/6<N$ and $\alpha(N)\ge j\ge10$.  By
Proposition~\ref{prop:allN},
$h_{\max}(n)\ge\Dseg(N)\ge(\alpha(N)-2)N/2\ge(\alpha(n)-3)\,n/12$.
\end{proof}

\begin{remark}
For $n=6(N-1)$ the semiorders of Theorem~\ref{thm:lower} have width
$n/2$: the $3(N-1)$ $a$-letters form an antichain, and each block's three
$a$-letters can be matched with its three $b$-letters.  Since $f\ge h$,
they also give polygons $Q(P,v)$ with $\Omega(n\alpha(n))$ vertices.
\end{remark}

\section{The upper bound}\label{sec:upper}

\begin{proposition}[Divide and conquer]\label{prop:dc}
For every word $w$ of length $m\ge1$ with any vectors,
\[
 h(G(w))\le m\lc\log_2m\rc+2m,\qquad f(G(w))\le 2m\lc\log_2m\rc+2m .
\]
\end{proposition}

\begin{proof}
For $m=1$, $G(w)$ is the segment $[0,v_{c_1}]$ for either kind of letter,
so $h,f\le2$.  Let $m\ge2$ and split $w=xy$ with $|x|=\lc m/2\rc$.  Let
$x_b$ be the $b$-letters of $x$ and $y_a$ the $a$-letters of $y$.  A cut
$t\le|x|$ excludes every $b$-letter of $y$ and frees every $a$-letter of
$y$, so $Z_t(w)=Z_t(x)+\sum_{c\in y_a}[0,v_c]$.  A cut $t=|x|+t'$ forces
every $a$-letter of $x$ and frees every $b$-letter of $x$, so
$Z_t(w)=s+\sum_{c\in x_b}[0,v_c]+Z_{t'}(y)$, where $s$ is the sum of the
vectors of the $a$-letters of $x$.  Minkowski addition of a fixed convex
set commutes with taking the convex hull of a union, so
\[
 G(w)=\conv\Bigl(\bigl(G(x)+\textstyle\sum_{c\in y_a}[0,v_c]\bigr)\cup
 \bigl(s+\textstyle\sum_{c\in x_b}[0,v_c]+G(y)\bigr)\Bigr).
\]
By Lemma~\ref{lem:ops},
$h(G(w))\le h(G(x))+h(G(y))+|y_a|+|x_b|$ and
$f(G(w))\le f(G(x))+f(G(y))+2(|y_a|+|x_b|)$, with $|y_a|+|x_b|\le m$.
Both halves have length at most $\lc m/2\rc$, and
$\lc\log_2\lc m/2\rc\rc=\lc\log_2m\rc-1$ for $m\ge2$, so by induction
$h(G(w))\le m(\lc\log_2m\rc-1)+2m+m$ and
$f(G(w))\le2m(\lc\log_2m\rc-1)+2m+2m$.
\end{proof}

Now let $P$ be any semiorder with $n\ge1$ elements, utilities $u_x$ and
threshold $\theta$.  Fix an offset $\omega\in\R$, and for $k\in\Z$ let
$B_k=\{x:\omega+k\theta\le u_x<\omega+(k+1)\theta\}$ and $b_k=|B_k|$.  Let
$\cK=\{k:B_k\ne\emptyset\}$, and for $k\in\cK$ let
$L_k=\bigcup_{k'\le k-2}B_{k'}$, let $P_k$ be the subposet induced on
$B_{k-1}\cup B_k$, $m_k=b_{k-1}+b_k$, and $c_k=\sigma(L_k)$.  Each $P_k$ is
a semiorder with utilities in $[\omega+(k-1)\theta,\omega+(k+1)\theta)$, as
in Section~\ref{sec:words}.

\begin{lemma}[Band localisation]\label{lem:band}
\begin{enumerate}[label=(\roman*)]
\item Each $B_k$ is an antichain, so $b_k\le r$, $m_k\le\min\{n,2r\}$ and
 $\sum_{k\in\cK}m_k\le2n$.
\item $J(P)=\bigcup_{k\in\cK}\{L_k\cup J:J\in J(P_k)\}$.
\item $h(P,v)\le\sum_{k\in\cK}h(P_k,v)$ and
 $f(P,v)\le\sum_{k\in\cK}f(P_k,v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Two utilities in one band differ by less than $\theta$.  An element of
$B_k$ lies only in $P_k$ and possibly in $P_{k+1}$.

(ii) Let $J\in J(P_k)$, $x\in L_k\cup J$ and $y<x$.  If $x\in L_k$ then
$u_y\le u_x-\theta<\omega+(k-2)\theta$, so $y\in L_k$.  If $x\in J$ then
$u_y<\omega+k\theta$, so $y\in L_k$ or $y\in B_{k-1}$, and in the second
case $y\in J$.  So $L_k\cup J$ is a down-set.  Conversely, the empty
down-set is $L_{k_0}\cup\emptyset$ for $k_0=\min\cK$.  If $I\ne\emptyset$,
let $z\in I$ have the largest utility and let $B_k$ contain it.  Then
$I\subseteq L_k\cup B_{k-1}\cup B_k$, and every $y\in L_k$ has
$u_y<\omega+(k-1)\theta\le u_z-\theta$, so $y<z$ and $y\in I$.  Hence
$I=L_k\cup J$ with $J=I\cap(B_{k-1}\cup B_k)\in J(P_k)$.

(iii) By (ii), $Q(P,v)=\conv\bigcup_k\bigl(c_k+Q(P_k,v)\bigr)$; apply
Lemma~\ref{lem:ops}(a).
\end{proof}

\begin{theorem}\label{thm:upper}
Let $P$ be a semiorder with $n\ge1$ elements and width $r$, and
$v\in(\R^2)^n$.  For every offset $\omega$,
\begin{align*}
 h(P,v)&\le\sum_{k\in\cK}\bigl(m_k\lc\log_2m_k\rc+2m_k\bigr)
 \le 2n\bigl(3+\lc\log_2r\rc\bigr),\\
 f(P,v)&\le\sum_{k\in\cK}\bigl(2m_k\lc\log_2m_k\rc+2m_k\bigr)
 \le 4n\bigl(2+\lc\log_2r\rc\bigr).
\end{align*}
In particular $h(P,v)\le10\,n\log_2(1+r)$, $f(P,v)\le16\,n\log_2(1+r)$, and
$f(P,v)\le4n(1+\lc\log_2n\rc)$.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:band}(iii), Lemma~\ref{lem:cut} and
Proposition~\ref{prop:dc} give the sums.  By Lemma~\ref{lem:band}(i),
$\lc\log_2m_k\rc\le1+\lc\log_2r\rc$ and $\sum_km_k\le2n$.  For the next
two bounds use $\lc\log_2r\rc\le2\log_2(1+r)$ and $1\le\log_2(1+r)$; for
the last use $m_k\le n$ instead.
\end{proof}

For a finer form, order the elements by utility (ties by a fixed labelling)
and let $q_j$ be the number of elements before the $j$th that are
incomparable with it, so that $\sum_jq_j=\inc(P)$.

\begin{corollary}\label{cor:inc}
\[
 h(P,v)\le(8+2\log_2e)\,n+2\sum_j\log_2(1+q_j),\qquad
 f(P,v)\le(12+4\log_2e)\,n+4\sum_j\log_2(1+q_j),
\]
and $\sum_j\log_2(1+q_j)\le n\log_2(1+\inc(P)/n)$.
\end{corollary}

\begin{proof}
For integers $a,b\ge0$ with $a+b\ge1$,
$(a+b)\log_2(a+b)\le a\log_2a+b\log_2b+a+b$ (with $0\log0=0$).  Each band
occurs in at most two pieces, so
$\sum_km_k\log_2m_k\le2n+2\sum_kb_k\log_2b_k$.  The $t$th element of $B_k$
in utility order ($t=0,1,\dots$) is incomparable with the $t$ earlier
elements of its band, so $q_j\ge t$ and
$\sum_{j\in B_k}\log_2(1+q_j)\ge\log_2(b_k!)\ge b_k\log_2b_k-b_k\log_2e$.
Therefore $\sum_km_k\log_2m_k\le(2+2\log_2e)n+2\sum_j\log_2(1+q_j)$.
Insert this in Theorem~\ref{thm:upper}, using
$\lc\log_2m\rc\le\log_2m+1$ and $\sum_km_k\le2n$.  The last inequality is
Jensen's inequality for the concave function $\log_2(1+x)$.
\end{proof}

\begin{remark}\label{rem:height2}
Lemma~\ref{lem:band} shows more generally: if every semiorder of height at
most two with $m\ge1$ elements has $h\le g(m)$, where $g(m)/m$ is
nondecreasing, then every semiorder with $n\ge1$ elements and width $r$ has
$h\le\sum_kg(m_k)\le2n\,g(d)/d$ with $d=\min\{n,2r\}$, and likewise for
$f$.  So the question for semiorders is the question for words.
\end{remark}

\section{Incidence posets}\label{sec:exp}

\begin{proposition}\label{prop:transfer}
Let $G=(V,E)$ be an undirected graph without loops, with terminals $s\ne t$ and edge
weights $c_e(\lambda)$ that are affine in $\lambda$ and nonnegative on an
open interval $\Lambda$.  If the minimum $s$--$t$ cut value $\mu(\lambda)$
has $B$ breakpoints in $\Lambda$, then the incidence poset $P$ of $G$, with
$|V|+|E|$ elements, has vectors $v$ with $h(P,v)\ge B+1$.  If the $c_e$
have integer coefficients, so does $v$.
\end{proposition}

\begin{proof}
For $U\subseteq V$ let $\mathrm{cut}(U)$ be the total weight of the edges
with exactly one end in $U$, and $d_u=\sum_{e\ni u}c_e$.  Then
$\mathrm{cut}(U)=\sum_{u\in U}d_u-2\sum_{e\subseteq U}c_e$.  Put
$\beta=1+\sum_ec_e$, give vertex $u$ the weight $-d_u$, add $\beta$ to the
weight of $s$ and $-\beta$ to that of $t$, and give edge $e$ the weight
$2c_e$; all are affine in $\lambda$.  A down-set consists of a vertex set
$U$ and some edges with both ends in $U$.  For $\lambda\in\Lambda$ all edge
weights are nonnegative, so for fixed $U$ an optimal down-set is obtained
by taking all of them (edges of weight zero may also be left out), with
value $\beta([s\in U]-[t\in U])-\mathrm{cut}(U)$, where $[\cdot]$
is $1$ if the condition holds and $0$ otherwise.  This is at least
$\beta-\sum_ec_e=1$ if $s\in U$ and $t\notin U$, and at most $0$
otherwise.  So on $\Lambda$ the optimal value is
$\varphi(\lambda)=\beta(\lambda)-\mu(\lambda)$, which has the same
breakpoints in $\Lambda$ as $\mu$, and Lemma~\ref{lem:count} gives
$h\ge B+1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:intro-exp}]
Mulmuley \cite[Section~3.2]{Mulmuley1999} constructs, for every $k\ge1$,
an undirected graph with $2k+2$ vertices, including $s$ and $t$, and
$2k^2+2k$ edges, whose edge weights are affine in $\lambda$ with integer
coefficients and positive on an interval $(-T,T)$, and whose minimum
$s$--$t$ cut value has at least $2^k-1$ breakpoints in $(-T,T)$.  (Section
numbers refer to the author's preprint of 27 May 1997.)
Proposition~\ref{prop:transfer} turns it into an incidence poset with
$2(k+1)^2$ elements and $h\ge2^k$.  For other sizes $n\ge18$ take the largest
$k$ with $2(k+1)^2\le n$ and add isolated vertices with zero weight, which
do not change $Q(P,v)$; then $k=\Omega(\sqrt n)$, and $f\ge h$.
\end{proof}

\begin{proposition}\label{prop:direct}
For every $k\ge1$ there is a graph with $2k$ vertices and $k(k-1)$ edges
whose incidence poset has integer vectors $v$ with $h(P,v)\ge2^k$.
\end{proposition}

\begin{proof}
Let $H_\lambda(x)=\sum_i(a_i\lambda+b_i)x_i+\sum_{\{i,j\}\in E}c_{ij}x_ix_j$
be a function of binary variables $x_i$, with constants $c_{ij}>0$ on the
edges of a graph.  In its incidence poset give vertex $i$ the vector
$(a_i,b_i)$ and edge $\{i,j\}$ the vector $(0,c_{ij})$.  A maximum-weight
down-set contains every edge whose two ends it contains, so the optimal
value at $\lambda$ is $\max_xH_\lambda(x)$.  We build $H$, on $2k$
variables, together with $2^k$ of its $4^k$ assignments, each the unique
maximizer of $H_\lambda$ at some witness $\lambda\in[-1,1]$, at distinct
witnesses.  The corresponding down-sets are then the unique optimal
down-sets at their witnesses, so their points are $2^k$ distinct unique
maximizers, and $h\ge2^k$.  Other assignments can be unique maximizers
elsewhere, so $h$ can be larger (for $k=2$ it is $5$).

Start with no variables and the single witness $0$.  Given a stage with
integer data, nonzero $a_i$ and a set of witnesses, let
$K=12\sum_i|a_i|+3$.  In a new parameter $u$, replace each vertex weight
$a_i\lambda+b_i$ by $3a_iu+b_i-2|a_i|$, add two vertices $z_+,z_-$ with
weights $Ku$ and $-Ku$, and add the edges $\{i,z_-\}$ for $a_i>0$ and
$\{i,z_+\}$ for $a_i<0$, each with $c=4|a_i|$.  For an old witness $t$ and
$s\in\{1,-1\}$ put $u=(t+2s)/3$, so that $1/3\le|u|\le1$ and $u$ has the
sign of $s$.  At such $u$, including $z_s$ adds at least $K/3>0$, and
including $z_{-s}$ adds at most $-K/3+4\sum_i|a_i|<0$, whatever the other
variables are; so every maximizer has $z_s=1$ and $z_{-s}=0$.  With these
values the coefficient of $x_i$ is
$3a_iu+b_i-2|a_i|+4|a_i|\,[\operatorname{sign}a_i=-s]=a_it+b_i$, so the
new objective equals the old one at $t$ plus $K|u|$.  Each old unique
maximizer at $t$ thus gives two new ones, at $(t+2)/3$ and $(t-2)/3$,
distinguished by $z_\pm$.  The data stay integral, the new $a$'s are
nonzero, and the witnesses stay in $[-1,1]$ and distinct.  After $k$ stages
there are $2k$ vertices and $\sum_{j<k}2j=k(k-1)$ edges.
\end{proof}

For $k=1$ the graph has no edges and its incidence poset is an antichain;
for $k\ge2$ the two vertices of the first stage and the two edges added
at the second stage induce a $2+2$, so the poset
is not a semiorder.

\section{Open questions}

For semiorders, $\Omega(n\alpha(n))\le h_{\max}(n)\le O(n\log n)$, and by
Remark~\ref{rem:height2} the question is entirely about semiorders of
height at most two, that is, about words.  We do not know the right order
of growth.  For bounded width the worst case is linear; the open question
is how it grows with the width $r$, between our $\Omega(n\alpha(n))$ at
$r=n/2$ and the upper bound $O(n\log(1+r))$.  For incidence posets, and for
posets of height two in general, the worst case lies between
$2^{\Omega(\sqrt n)}$ and the trivial $2^n$.

\paragraph{Computations.}  A first program computed $h$ and $f$ exactly,
in integer and rational arithmetic.  (a) On all $1{,}944{,}180$ nonempty
inputs with at most four elements, sorted utilities in $\{0,\dots,4\}$,
$\theta\in\{1,2\}$, $\omega\in\{0,\tfrac12\}$ and vectors in
$\{-1,0,1\}^2$ (the run also included the four empty inputs), and on
$6{,}000$ random semiorders with $5$ to $10$ elements, it enumerated all
down-sets and checked Lemma~\ref{lem:cut} on every piece, parts (ii) and
(iii) of Lemma~\ref{lem:band} and the bounds on the $m_k$ in part (i), the
bounds of Proposition~\ref{prop:dc} on every piece, the two chains of
inequalities displayed in Theorem~\ref{thm:upper}, and the identity
$\sum_jq_j=\inc(P)$.
(b) It checked the one-step inequality in the proof of
Proposition~\ref{prop:dc} at all $5{,}948$ splits of $1{,}500$ random words
of length at most $9$.  (c) On $400$ random semiorders with $11$ to $120$
elements it computed the polygon of each piece from its word and the
polygon of the whole semiorder by a separate method, without enumerating
down-sets, so there the bounds were tested but not the identities of
Lemmas~\ref{lem:cut} and~\ref{lem:band}(ii).  No violation
was found.  A second program, written independently, made $325{,}666$
evaluations on weighted semiorders and $1{,}503{,}032$ split checks, which
overlap the tests above, also without violation.  For the posets of
Proposition~\ref{prop:direct} with $k\le8$ we computed
$h=2,5,11,23,47,95,191,383$ (for $k\le4$ also by enumerating all
down-sets), and the construction of Theorem~\ref{thm:lower} gave
$h\ge D(\mathcal L)$ on each of $396$ random segment families that satisfy
the assumptions of Section~\ref{sec:lower}.  These tests
are evidence, not part of the proofs.  The programs are provided as
ancillary files with this paper.

\paragraph{Formal proofs.}  The main results have been proved in Lean~4 with
Mathlib; the files are ancillary to this paper.  Proved there without
further assumptions are the first statement of Lemma~\ref{lem:count} for the
polygons $Q(P,v)$,
Theorem~\ref{thm:intro-upper} (with the constants $13$ for $h$ and $22$ for
$f$ in the bounds by $\inc(P)$), the bounds of Theorem~\ref{thm:upper} with
$\log_2(1+r)$, Corollary~\ref{cor:inc}, the conclusion of
Theorem~\ref{thm:lower} for semiorders, the first statement of Theorem~\ref{thm:intro-lower},
Proposition~\ref{prop:transfer} for simple graphs, and
Proposition~\ref{prop:direct}.  Proposition~\ref{prop:allN} and the second
statement of Theorem~\ref{thm:intro-lower} are proved there from the facts
quoted from \cite{WiernikSharir1988}, and the first statement of
Corollary~\ref{cor:intro-exp} from the one quoted from \cite{Mulmuley1999};
these facts are hypotheses of the formal theorems.  The formal proofs work
with the down-sets directly and not with cut words.  Not formalized are the
second statement of Lemma~\ref{lem:count}, the statements on cut words, the
last statement of Corollary~\ref{cor:intro-exp}, and the remarks.

\section*{Use of AI tools}
I did this work with an AI workflow that I designed and run.  In it,
OpenAI's GPT found the constructions behind Theorem~\ref{thm:intro-lower}
and Proposition~\ref{prop:direct} and the argument of
Proposition~\ref{prop:allN}, and Anthropic's Claude wrote the text and the
proof of the upper bound.  Each proof was checked by the model that did not
write it.  Google's Gemini then checked the proofs of Sections~\ref{sec:prelim}--\ref{sec:exp} in four copies of the
text into which six errors had been put on purpose; it found all six.  Claude also wrote the formal proofs, which were
checked by Lean, and GPT compared their statements with those of the paper.  The upper bounds were tested by exact computation
on about $1.95$ million instances, as described above.


\begin{thebibliography}{99}

\bibitem{AviranOnn2002}
S. Aviran and S. Onn, Momentopes, the complexity of vector partitioning,
and Davenport--Schinzel sequences, \emph{Discrete Comput. Geom.}
\textbf{27} (2002), 409--417.

\bibitem{Balinski1970}
M. L. Balinski, On a selection problem, \emph{Management Sci.} \textbf{17}
(1970), 230--231.

\bibitem{BlackCriado2026}
A. E. Black and F. Criado, Random shadows of fixed polytopes,
\emph{Discrete Comput. Geom.} \textbf{76} (2026), 2719--2737.

\bibitem{Eppstein2018}
D. Eppstein, The parametric closure problem, \emph{ACM Trans. Algorithms}
\textbf{14}(1) (2018), 1--22; arXiv:1504.04073.

\bibitem{Gebendorfer2026}
J. J. Gebendorfer, Polynomial face bounds for formulas of Minkowski sums and
convex hulls, Zenodo (2026), doi:10.5281/zenodo.25108552.

\bibitem{HayosoAi2026}
HayosoAi (Z. Loevseth), Largest-index zonotope bounds for planar projections
of semiorder ideals, preprint, version 1, August 2026,
\url{https://zackaryloevseth.github.io/research-portfolio/assets/publications/semiorder/manuscript.pdf}.

\bibitem{Mulmuley1999}
K. Mulmuley, Lower bounds in a parallel model without bit operations,
\emph{SIAM J. Comput.} \textbf{28} (1999), 1460--1509.

\bibitem{NRTW2025}
L. Nemesch, S. Ruzika, C. Thielen and A. Wittmann, A survey of exact and
approximation algorithms for linear-parametric optimization problems,
arXiv:2501.11544 (2025).

\bibitem{Rhys1970}
J. M. W. Rhys, A selection problem of shared fixed costs and network flows,
\emph{Management Sci.} \textbf{17} (1970), 200--207.

\bibitem{Stanley1986}
R. P. Stanley, Two poset polytopes, \emph{Discrete Comput. Geom.}
\textbf{1} (1986), 9--23.

\bibitem{WiernikSharir1988}
A. Wiernik and M. Sharir, Planar realizations of nonlinear
Davenport--Schinzel sequences by segments, \emph{Discrete Comput. Geom.}
\textbf{3} (1988), 15--47.

\end{thebibliography}
\end{document}